\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{17354A}
\definecolor{sea}{HTML}{006B66}
\definecolor{terra}{HTML}{AB4424}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={The Manipulation Paradox: Evolutionary Origins, Escalation and Collapse of Autonomous Cognition},pdfauthor={Viktor Diakin},pdfsubject={Viramelis IV, version 4.0}}
\newtheoremstyle{vir}{8pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{vir}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\logit}{\operatorname{logit}}
\newcommand{\meta}[1]{{\sffamily\color{sea}\footnotesize\bfseries #1}}
\begin{document}
\thispagestyle{empty}
\noindent\meta{VIRAMELIS IV\quad / \quad VQ-FOUNDATIONS-12}\hfill\meta{VERSION 4.0\quad / \quad 12 DECEMBER 2026}
\par\smallskip\hrule height .55pt\relax
\vspace{6mm}
\noindent{\color{ink}\fontsize{25}{29}\selectfont\bfseries The Manipulation Paradox:\par}
\noindent{\color{ink}\fontsize{17}{21}\selectfont\bfseries Evolutionary Origins, Escalation and Collapse\\of Autonomous Cognition\par}
\vspace{3mm}
\noindent{\large Viktor Diakin}\quad {\small Viramelis Research Laboratory}\par
\noindent{\small Revision of \href{https://hexagonmath.org/2612.00588v1}{hexagon:2612.00588v1}\enspace $\cdot$\enspace Research draft\enspace $\cdot$\enspace Disclosure in Section~\ref{sec:record}.}
\begin{abstract}
When does social influence make it worthwhile to check a command? A binary decision model separates the value of detecting an error from the probability of gaining access to a second source. Coupling declining reliability with declining access yields two selection thresholds, nonlinear centers and a sliding-cycle transition. Complementary social signals can also sustain verification without a private source. A coordination model and a finite adversarial game give conditions for its spread and escalation. We then distinguish an observed purchase from an evolving trait. Two published receiver experiments measure purchases with guaranteed access. Their aggregate rates constrain a belief tail under explicit assumptions. We prove that access levels approaching certainty identify the joint distribution of responsive types, whereas finitely many levels can leave nearly unit ambiguity in a purchase rate elsewhere. A randomized fee directly measures the value of optional verification. Four linked conditions and a known endpoint bound its maximal value within $1/512$ of the reward before sampling error. Heterogeneity permits arbitrarily many separate regions of positive selection. For a specified mixture, restoring access from one eighth to one half must raise a 30\% population purchase rate to at least 82.5\%. This conditional prediction awaits a behavioral test.
\end{abstract}
\section{Introduction}
Porshnev described suggestion, resistance to suggestion, and resistance to that resistance as interacting processes in human social and cognitive history \cite{porshnev,porshnevbook}. An operational question suggested by this account is whether the capacity to evaluate a social command can itself become advantageous because other agents benefit from erroneous compliance, and whether such selection can extend to progressively deeper evaluation. We distinguish the origin of a selectable verification trait, its spread, its escalation and its collapse. A separate question is whether communication becomes informative through mutual benefit. Conflict and cooperation are different mechanisms; their mathematical connection is made explicit below.

Two experimental treatments can produce the same fall in checking for different reasons. One improves advice. The other makes the answer harder to obtain. We ask which observations can distinguish these mechanisms and whether they suffice to measure the payoff that would favor a verification trait. Sections~\ref{sec:people}--\ref{sec:trait} develop these questions for a receiver who can decline a check. They extend the earlier models of an obligatory verification strategy, complementary communication and escalating depth.

The project builds on VQ-12 and work on manipulation and resistance \cite{gonzalez,zareyan}, individual and social learning \cite{enquist}, and feedback in evolutionary games \cite{weitz}. We use cognition in a limited operational sense, as the acquisition and integration of information. Social roles describe strategies. The models leave open the historical development of human cognition.

\section{The value of verification}
Let the world state $S\in\{0,1\}$ have equal prior probabilities. A command $C$ and a second signal $I$ have symmetric conditional accuracies $p,q\geq 1/2$. In the baseline model, $p=1-m/2$, where $m\in[0,1]$ is manipulation intensity, and access to $I$ occurs independently of state and signals with probability $1-m$. A verifier pays $c>0$ per decision even when access fails. Correct choice has payoff one; a nonverifier follows $C$.
\begin{theorem}[Exact robustness to signal dependence]\label{th:dep}
Write $t_s=\Pr(C=I=S\mid S=s)$ and $\delta=t_0-t_1$. Feasibility is $p+q-1\leq t_s\leq\min(p,q)$. The optimal accuracy given both signals is
\begin{equation} A=\frac{1+\max(p+q-1,|\delta|)+\max(|p-q|,|\delta|)}{2}.\label{eq:A}\end{equation}
In particular $A=\max(p,q)$ if and only if $|\delta|\leq |p-q|$. If this holds for all $m$, the original gain, its derivative and all dynamics depending on that gain are unchanged:
\begin{equation}G(m)=(1-m)\pos{q-1+m/2},\qquad f(m)=G(m)-c.\label{eq:G}\end{equation}
\end{theorem}
\begin{proof} In observation order $(00,01,10,11)$ the state-conditional rows are $(t_0,p-t_0,q-t_0,1-p-q+t_0)$ and $(1-p-q+t_1,q-t_1,p-t_1,t_1)$. Their differences are $\delta\pm(p+q-1)$ and $-\delta\pm(p-q)$. Using $|v+w|+|v-w|=2\max(|v|,|w|)$, total variation is the sum of the two maxima in \eqref{eq:A}. Bayes accuracy is $(1+\TV)/2$. Since $p+q-1\geq|p-q|$, the equality criterion follows. Independent access makes the gain $(1-m)(A-p)$.\end{proof}
Put $a=2(1-q)$, $b=(1+a)/2$, $L=(1-a)/2$ and $H=L^2/2$. On $m>a$, $G=(1-m)(m-a)/2=H-(m-b)^2/2$; below $a$, $G=0$. Thus $m=b=3/2-q$ maximizes $G$ for $q>1/2$. For $0<c<H$, positive selection occurs exactly on $(l,u)$, where
\begin{equation} l=b-\sqrt{2(H-c)},\qquad u=b+\sqrt{2(H-c)}.\label{eq:roots}\end{equation}
For $q=1$, the maximum $1/8$ occurs at $m=1/2$: the command is correct with probability $3/4$, access is $1/2$, and the verifier is correct with probability $7/8$ before cost. The two sides of the interval correspond to reliable commands and restricted access, respectively.

\paragraph{A marginally useless but jointly valuable cue.} For $q=1/2$, take $t_0=1/2$ and $t_1=p-1/2$ with $p=1-m/2$. Equation \eqref{eq:A} now gives $G=(1-m)\pos{m-1/2}$. Its maximum is $1/16$ at $m=3/4$, with two roots $3/4\pm\sqrt{1/16-c}$ for $0<c<1/16$. These are selection thresholds in $m$, not a claim that the original bifurcation diagram in the cost parameter transfers to this altered payoff.

\section{Coevolution of verification and manipulation}\label{sec:phase}
Let $x$ be verifier frequency, $k\geq0$ the curvature of manipulation cost and $\eta>0$ the adaptation rate. The manipulator's payoff is $m/2-xG(m)-km^2/2$. Replicator selection and a bounded gradient response give
\begin{equation}\dot x=Xf(m),\qquad \dot m=\eta M B(x,m),\quad B=1/2-km-xG'(m),\quad X=x(1-x),\ M=m(1-m).\label{eq:ode}\end{equation}
At $m=a$ the convex Filippov inclusion is used. We use $D(p\Vert x)=p\log(p/x)+(1-p)\log((1-p)/(1-x))$ with the usual endpoint limits, and $\logit x=\log(x/(1-x))$. Write $e=\min(1,1/(2k))$ for $k>0$ and $e=1$ for $k=0$; $E=(0,e)$ is extinction. For $0<c<H$ set $K_1=1/(2u)$, $K_2=1/(2l)$, $k_0=1/(2b)$, $d=1/2-kb$ and
\[F(m)=\frac{km-1/2}{m-b}=k-\frac{d}{m-b},\qquad P_r=(F(r),r),\quad r=l,u.\]
\begin{theorem}[Perfect private signal]\label{th:perfect}
For $q=1$ and $0<c<1/8$, all interior trajectories have the following limits.
\begin{center}\begin{tabular}{ll}\toprule
Parameter & Limit $(x,m)$\\\midrule
$0\leq k\leq1/2$ & $(0,1)$\\
$1/2<k\leq K_1$ & $E$\\
$K_1<k<1$ & $P_u$\\
$k=1$ & $(1,s),\ l<s<u$\\
$1<k<K_2$ & $P_l$\\
$k\geq K_2$ & $E$\\\bottomrule
\end{tabular}\end{center}
Every $s\in(l,u)$ is attained at $k=1$ by some interior start.
\end{theorem}
\begin{proof} For $k\leq1/2$, minimizing $B=(1-x)/2+(x-k)m$ over $x$ shows $m\to1$, then $x\to0$. For $k>1/2$, $k\ne1$, take $(p_*,r)$ from the table and let $V=D(p_*\Vert x)+D(r\Vert m)/\eta$, where $D$ is binary relative entropy. Direct differentiation yields
\[\dot V=(x-p_*)f(r)+[(x+p_*)/2-k](m-r)^2.\]
The first term is nonpositive. For extinction and the lower branch the quadratic coefficient is strictly negative. On the upper branch use $2k-1-p_*=(1-k)(1-u)/(u-1/2)>0$. Compact sublevels (including the boundary $x=0$ when $p_*=0$) and the invariant set in $m=r$ imply the stated limits. At $k=1$, $B=(1-x)(b-m)$ and $m$ moves toward $b$ monotonically. Off $b$ the integral $-\log x+W(m)$ is constant with $W'=-f/[\eta M(m-b)]$ and $W(r)=0$ for the root on that side. $W$ has a strict minimum at $r$ and diverges near $b$. Hence $x\to1$, and the limiting $m$ lies strictly between $r$ and $b$. Every such point is obtained by taking $m_0$ between $r$ and $s$ and $x_0=\exp(W(m_0)-W(s))$. On $b$, $x\to1$ directly.\end{proof}
\subsection{Imperfect signals, centers and sliding}
For $0<a<1$, $0<c<H$, define $D_l=1-a/(2l)$, $D_u=1-a/(2u)$ and $K_a=1/(2a)$. Then
\[1/2<K_1<D_l<k_0<D_u<K_2<K_a.\]
The upper interior equilibrium exists for $K_1<k<D_u$, the lower for $D_l<k<K_2$. Their determinant is $\eta MX(r-b)^2$ and trace is $-\eta Md/(r-b)$, so the upper branch attracts for $k<k_0$ and the lower for $k>k_0$; the reverse branches repel. The line $m=b$ points upward for $k<k_0$ and downward for $k>k_0$. On $m=a$, normal velocities divided by $\eta a(1-a)$ are $A_0=1/2-ka$ and $A_0-Lx$. If $1/2<k<K_a$, the attracting sliding segment is $x>s=A_0/L$; exit is at $T=(s,a)$ and its duration from $x_i>s$ equals $(\logit x_i-\logit s)/c$. At $k=K_a$ exit is only asymptotic; at $k\leq1/2$ the wall points upward, and at $k>K_a$ downward.

\begin{theorem}[Attracting strips and critical integrability]\label{th:strips}
For $k<k_0$, the upper strip $m>b$ is forward invariant and its interior trajectories converge to $E$ when $k\leq K_1$, otherwise to $P_u$. For $k>k_0$, the lower region $m<b$ is forward invariant and its interior trajectories converge to $P_l$ when $k<K_2$, otherwise to $E$. For $k=k_0$ both smooth strips contain nonlinear centers $P_l,P_u$. The upper strip is filled by periodic orbits apart from its center. In the lower strip the family terminates at the orbit tangent to the switching line; trajectories reaching the sliding segment subsequently follow that orbit. The upper periodic annulus has the boundary heteroclinic circuit $(0,b)\to(1,b)\to(1,1)\to(0,1)\to(0,b)$.
\end{theorem}
\begin{proof} On the active side, $B=(m-b)(x-F(m))$. For the candidate equilibrium $(p_*,r)$ with $a<r<1$, use
\[V=D(p_*\Vert x)-\int_r^m\frac{f(z)-f(r)}{\eta z(1-z)(z-b)}\,dz.\]
Its derivative is $(x-p_*)f(r)+(F(m)-p_*)(f(m)-f(r))$. In the upper attracting strip $F$ increases while $f$ decreases; in the lower attracting strip $F$ decreases while $f$ increases. Thus the derivative is negative away from the equilibrium layer. The integral is nonnegative, diverges at $b$, and at $1$ in the upper strip; on the wall the derivative is $-c(x-p_*)<0$ during sliding. Compact sublevels and invariance prove convergence. For $k\leq1/2$, the signs of $B$ give $m\to1$; for $k\geq K_a$, the lower strip approaches or crosses the wall and the scalar inactive equation gives $m\to e,x\to0$.

At $k=k_0$, $F=k_0$ and $V$ with $f(r)=0$ is a first integral. Its two terms have strict minima at $x=k_0,m=r$. The upper integral diverges at both strip endpoints and entropy diverges at $x=0,1$, so regular levels are simple closed curves with nonvanishing velocity. The lower integral diverges at $b$ and is finite at $a$; levels below its wall value close, the equal level touches $(k_0,a)$, and larger levels reach the attracting wall and exit at this same tangent point. On $b$, $x\to1$. The four boundary arrows follow directly from the scalar edge equations; each interior periodic orbit has finite, fixed energy.\end{proof}
The small-amplitude period at $P_r$ is $2\pi/(|r-b|\sqrt{\eta r(1-r)k_0(1-k_0)})$. Off $k_0$, the Dulac multiplier $1/[XM(m-b)]$ has divergence $-\eta d/[X(m-b)^2]$, excluding smooth closed orbits in either strip. A cycle with positive sliding duration must pass through the unique $T$.

\subsection{The global shooting threshold}
In $D_l<k<k_0$ set $n=a/[2(1-k)]$, $N_*=(1,n)$; here $a<l<n<b$. The orbit from $T$ either reaches $m=n$ with $x<1$ (then escapes to the upper attractor), returns to $m=a$ at $x>s$ (then closes a unique locally attracting sliding cycle), or approaches $N_*$. The threshold is characterized by this connection.
\begin{theorem}[Unique sliding-cycle transition]\label{th:shoot}
For fixed $q\in(1/2,1)$, $0<c<H$ and $\eta>0$ there is exactly one $k_*\in(D_l,k_0)$ for which $T\to N_*$. Below $k_*$ the shot escapes; above it the shot returns and closes a sliding cycle. The function $k_*(q,c,\eta)$ is smooth and $\partial k_*/\partial c>0$; $k_*\to k_0$ as $c\uparrow H$.
\end{theorem}
\begin{proof} Set $z=\logit x$ and rescale time by $d\tau/dt=\eta M(b-m)$. The equations in the strip become $z'=g(m)=f(m)/[\eta M(b-m)]$, $m'=w=F(m)-x$ with $F=k_0+(k_0-k)h$, $h=m/(b-m)$. The function $D(F(l)\Vert x)+\int_l^m g(v)dv$ strictly increases on nonconstant trajectories. It excludes compact recurrent sets, and the signs at $x=0,1$ leave only the three stated outcomes. At $D_l$ the shot crosses $l=n$; near $k_0$ it returns below the wall in the smooth continuation, since its energy increases relative to the tangent level. Both outcomes are open, giving at least one connection.

On a connection $w>0$ throughout: after a maximum above $l$, a subsequent minimum below $l$ would lie on $x=F(m)$ where the increasing energy is smaller than at $T$ (the energy on that curve decreases from $a$ to $l$). This is impossible. Compare the logit values of the shot and the stable separatrix on $m=l$, writing their difference as $J$. The integrating factor $E_0=\exp(-\int_0^\tau F_m\,dv)$ in the planar variational determinant identity gives, at a connection,
\[J_k=\frac{I_k}{E_l w_l},\quad J_c=-\frac{I_c}{E_l w_l},\quad I_k=\int_0^\infty E_0 h g\,d\tau,\quad I_c=\int_0^\infty\frac{E_0w}{\eta M(b-m)}\,d\tau>0.\]
The initial endpoint term vanishes because the variation of $T$ is tangent to the initial vector; at the saddle the stable manifold varies smoothly in $1-x$ and $E_0$ decays exponentially. The moving section terms cancel. To see $I_k>0$, use $(E_0w)'=-E_0Xg$, $(E_0h)'=E_0h_m(k_0-x)$, so $\int E_0Xg=0$. Put $\lambda=h(l)/X(s)$ and integrate $E_0(h-\lambda X)\,dz$. Each logit between its minimum and its initial value is visited twice. At paired visits $E_->E_+$ and $h_-<h(l)<h_+$. If $x\leq k_0$, then $E_+h_+\geq E_-h_-$ by the second identity on the interval between visits. If $k_0<x\leq s$, $\lambda X(x)\geq h(l)$, since $k_0>1/2$. In either case the paired contribution $E_+h_+-E_-h_-+\lambda X(x)(E_--E_+)$ is strictly positive. After the final return to the initial logit, $x>s$ and $h>h(l)$ give a positive unpaired contribution. Thus $J_k>0$. Negative $J$ escapes and positive $J$ returns by scalar comparison of $dz/dm=g/(F-x)$ on the increasing branch. Every connection therefore crosses in the same direction. Closedness of the connection set between any two hypothetical connections and isolation of its zeros exclude multiple connections. Implicit differentiation gives $\partial k_*/\partial c=I_c/I_k>0$. The endpoint limit follows by squeezing between $D_l$ and $k_0$.\end{proof}
For other interior starts, the attracting-strip result applies upon crossing $m=b$. Outside the attracting strip all starts cross into it if $k\leq D_l$ or $k\geq D_u$ (excluding $k_0$). For $D_l<k<k_0$ the exceptional outcomes are the lower source, approach to the boundary saddle, or wall capture followed by the shot just classified. For $k_0<k<D_u$ they are the upper source and the stable branch of the boundary saddle. These follow from the reversed monotonicity of the same entropy integral on the repelling strip and the edge signs: $m=n$ is a one-way exit, and neither corner on $m=1$ can trap an interior trajectory there. At $k_*$ the wall-to-saddle connection plus boundary and sliding arcs is not a periodic solution. For $q=1/2$ or $c>H$, $f$ is uniformly negative and every interior start tends to $E$. At $c=H>0$, $x$ is nonincreasing; if its limit is positive then $m\to b$, forcing $k=k_0$. For $k=k_0,c=H$, the integral $D(k_0\Vert x)+\int_b^m (v-b)/(2\eta v(1-v))dv$ is constant on active smooth pieces and nonincreasing during sliding. It excludes $x\to0$, hence the limit is some $(x_*,b)$ with $0<x_*<1$. Off $b$, $x_*<k_0$ for imperfect signals. On the boundary of the square, the edges $m=0,1$ have $\dot x=-cX$, $x=0$ has $\dot m=\eta M(1/2-km)$, and $x=1$ has normal factors $1/2-km$ below $a$, $(1-k)m-a/2$ above it, with stationary wall point exactly for $1/2\leq k\leq K_a$. For $q=1$ the latter factor is $(1-k)m$; for $q=1/2$ the entire right edge follows the inactive equation. The obligatory-check dynamics here assume $c>0$.
\section{Countersuggestion without a private source}
Let $C_1,C_2$ be two social messages, each conditionally uniform in both world states. Set $h_s=\Pr(C_1\ne C_2\mid S=s)$. The messages need not be conditionally independent.
\begin{theorem}[Information in disagreement]\label{th:disagree}
Obedience to $C_1$ has accuracy $1/2$. A rule which retains $C_1$ when the messages agree and chooses the state with greater conflict frequency when they disagree has accuracy $1/2+|h_1-h_0|/4$. The optimal unrestricted joint rule has accuracy $1/2+|h_1-h_0|/2$. In particular the restricted countersuggestion trait invades a population of obedient agents precisely when its constant cost $c_s<|h_1-h_0|/4$.
\end{theorem}
\begin{proof} Conditional uniformity implies probabilities $(1-h_s)/2$ for each agreement and $h_s/2$ for each disagreement. Choosing the more likely state on disagreement gives the stated gain over obedience, which is correct on half of the disagreements in either state. Optimizing on agreement as well gives the same additional gain. Subtract the cost to obtain the invasion condition. If $h_1=h_0$, the full joint distribution is independent of $S$.\end{proof}
For $h_0=0,h_1=1$, the parity $C_1\oplus C_2=S$ gives the sequence of accuracies $1/2,3/4,1$. There is no independent private observation; the pair is nevertheless informative. Mere disagreement without a state-dependent joint distribution cannot generate information.

\section{Joint evolution of communication and comparison}
The preceding theorem treats signal statistics as fixed. Now let $x$ denote the frequency of comparing listeners and $y$ the frequency of informative advisors (a new model, not the $x,m$ dynamics of Section~\ref{sec:phase}). An informative advisor pays $c_y$ to supply a usable social relation; a comparing listener pays $c_x$ to use it. Both receive a normalized incremental payoff $\gamma>0$ only when the two complementary traits meet. Such a payoff is realizable by the restricted rule of Theorem~\ref{th:disagree} with $\gamma=1/4$ and equal benefits per correct decision. With random matching,
\begin{equation}\dot x=x(1-x)(\gamma y-c_x),\qquad \dot y=y(1-y)(\gamma x-c_y).\label{eq:coord}\end{equation}
\begin{theorem}[Coordination boundary]\label{th:coord}
For $0<c_x,c_y<\gamma$, the corner states $(0,0)$ and $(1,1)$ attract open sets, separated in the interior by the stable manifold of the saddle $(x_*,y_*)=(c_y/\gamma,c_x/\gamma)$. The separating curve is the branch through the saddle satisfying
\[D(y_*\Vert y)=D(x_*\Vert x),\qquad (x-x_*)(y-y_*)\leq0.\]
For $c_x=c_y=\gamma/2$ the boundary is exactly $x+y=1$: all interior starts above it tend to $(1,1)$ and below it to $(0,0)$.
\end{theorem}
\begin{proof} Differentiation gives $dD(x_*\Vert x)/dt=(x-x_*)(\gamma y-c_x)$ and the analogous identity for $y$, so their difference is constant. The interior saddle has opposite-sign eigenvalues and its stable eigenvector has opposite-sign components. The opposite-side branches of the zero level are graphs extending to opposite corners, since relative entropy is strictly monotone away from its minimum and diverges at the endpoints. On these branches the signs of both derivatives direct motion toward the saddle. The other zero-level branches lie in the two aligned quadrants and move away from the saddle. Away from the stable curve an interior trajectory must enter an aligned quadrant: in either opposite-side quadrant both coordinates move monotonically until they cross a nullcline or tend to the saddle. In an aligned quadrant monotonicity gives the corresponding corner. In the symmetric case the stable graph is $y=1-x$ by $D(1/2\Vert y)=D(1/2\Vert x)$. Alternatively $\dot x+\dot y=\gamma(x+y-1)(x+y-2xy)/2$.\end{proof}
For $\gamma=1/4,c_x=c_y=1/8$, the start $(.30,.75)$ fixes both traits, even though $y$ initially decreases. Each trait separately is disfavored in the absence of the other.
\begin{proposition}[Invasion of a bundled trait under assortment]\label{th:assort}
Suppose one heritable type carries both traits, paying $c_x+c_y$, receiving $2\gamma$ only in matches with another carrier. Noncarriers receive zero incremental payoff. If the probability a carrier meets a carrier is $\rho+(1-\rho)z$ at carrier frequency $z$, invasion from arbitrarily small positive frequency with a strictly positive limiting advantage occurs if and only if $2\gamma\rho>c_x+c_y$. In the symmetric numerical example this requires $\rho>1/2$.
\end{proposition}
\begin{proof} The payoff difference is $2\gamma[\rho+(1-\rho)z]-c_x-c_y$. Take $z\downarrow0$. At equality the limiting advantage is zero, though for $\rho<1$ it is positive at every positive $z$.\end{proof}
\begin{theorem}[An adversarial route through the coordination barrier]\label{th:bridge}
Assume the same comparison trait can also be used in a separate class of antagonistic encounters. Let its additional expected payoff advantage (net of any extra per-encounter costs) be $h\geq0$, independent of $x,y$. The coupled replicator equations are \eqref{eq:coord} with $\gamma y-c_x$ replaced by $\gamma y+h-c_x$. If $h>c_x$ and $0<c_y<\gamma$, then every interior trajectory tends to $(1,1)$. In the symmetric coordination case a sufficiently long finite pulse of such $h$ also suffices: after the pulse, if $x+y>1$, both traits fix even when $h$ returns to zero.
\end{theorem}
\begin{proof} The listener logit grows at rate at least $h-c_x>0$, so $x\to1$. The advisor logit then eventually grows at a rate bounded below by a strictly positive constant because $\gamma>c_y$. Hence $y\to1$. A trajectory under the pulse therefore eventually enters $x+y>1$; after removal of $h$, Theorem~\ref{th:coord} applies.\end{proof}
This bridge is a shared-trait model, not an identification of conflicting and aligned interests. For example $h$ may be the frequency of antagonistic encounters times the accuracy gain from Theorem~\ref{th:disagree}, with payoff units adjusted for the two encounter types. Transfer of the same comparison skill across contexts and an exogenous or sufficiently persistent adversarial advantage are explicit hypotheses.

\section{Selection for the depth of cognitive processing}
\subsection{Social traces and an exact lower bound}
Let the sender choose depth $d\in\{0,\ldots,N\}$ and the listener choose capacity $r\in\{0,\ldots,N\}$. The choices are simultaneous. Depth is public at the subsequent decoding stage; the binary state $S$ remains unknown. An honest sender ($d=0$) supplies $C=S$. For $d\geq1$, draw $B\sim\mathrm{Bernoulli}(p)$ and $E\sim\mathrm{Bernoulli}(\epsilon)$ independently of each other and of $S$, with $0<\epsilon<p<1/2$, and give $C=S\oplus B$. The observable social trace $Z\in\{0,1\}^d$ is uniform among vectors with parity $B\oplus E$. The listener may inspect at most $r$ distinct coordinates, adaptively if desired. Sender and listener respectively benefit from error and correct choice.
\begin{lemma}[Exact query depth]\label{lem:parity}
If $r<d$, no randomized adaptive strategy can reduce the error probability below $p$. If $r\geq d$, minimum error is $\epsilon$. Thus attaining any accuracy strictly above $1-p$ requires all $d$ coordinates in the worst case under a hard query budget.
\end{lemma}
\begin{proof} Any fixed assignment of $k<d$ coordinates has exactly $2^{d-k-1}$ extensions of either parity. Its distribution is identical conditional on each $B,E$. The same count applies at every leaf of a deterministic adaptive tree making fewer than $d$ queries; randomized trees are mixtures of such trees. Also $C$ is independent of $B,E,Z$ because $S$ is uniform and independent. Consequently the best rule with fewer than $d$ queries follows $C$. Full parity gives a binary symmetric observation of $B$ with noise $\epsilon$. Since $\epsilon<p<1/2$, estimating $B$ by this parity is optimal for both observed values, yielding error $\epsilon$.\end{proof}
The loss table is therefore $L(0,r)=0$, $L(d,r)=p$ for $d>r$, and $L(d,r)=\epsilon$ for $1\leq d\leq r$. The parity fact itself is elementary; its role here is to prevent a simpler observational shortcut from explaining success.
\subsection{Finite strategic escalation and its equilibrium}
Put $\Delta=p-\epsilon>0$. Sender and listener payoffs are
\[U(d,r)=L(d,r)-\alpha d,\qquad V(d,r)=1-L(d,r)-\beta r,\]
where $\alpha,\beta>0$ are per-level costs.
\begin{theorem}[Escalation and unique equilibrium]\label{th:race}
If $0<\alpha<\epsilon$, $\alpha(N-1)<\Delta$, and $0<\beta<\Delta/N$, the unique listener best response to honesty is $r=0$. Starting at $(0,0)$, alternating fixation of unique best responses yields
\[(1,0)\to(1,1)\to(2,1)\to(2,2)\to\cdots\to(N,N).\]
Each step is strictly profitable to the changing role. For $N\geq2$, the unique Nash equilibrium has full support on levels $1,\ldots,N$ in both roles, with
\begin{align*}
\Pr(D=1)&=1-(N-1)\beta/\Delta,&\Pr(D=j)&=\beta/\Delta\quad(2\leq j\leq N),\\
\Pr(R=j)&=\alpha/\Delta\quad(1\leq j<N),&\Pr(R=N)&=1-(N-1)\alpha/\Delta.
\end{align*}
The expected levels are $\mathbb E R=N-\alpha N(N-1)/(2\Delta)$ and $\mathbb E D=1+\beta N(N-1)/(2\Delta)$. For $N=1$ the equilibrium is pure $(1,1)$.
\end{theorem}
\begin{proof} At honesty, extra queries only cost. For $d>0$, the only candidates for the listener's best response are $r=0,d$, with difference $\Delta-\beta d>0$ favoring $d$. For $r=0$, the best sender level is $1$, with $p-\alpha>0$. For $1\leq r<N$, the best detected level is $1$ (payoff $\epsilon-\alpha>0$) and the best undetected level is $r+1$; their difference in favor of the latter is $\Delta-\alpha r>0$. For $r=N$, sender level $1$ wins. This proves the path, not irreversible fixation at its endpoint.

In the proposed mixed equilibrium, adjacent sender payoffs differ by $\Delta\Pr(R=d)-\alpha$, zero for $1\leq d<N$. Adjacent listener payoffs differ by $\Delta\Pr(D=r)-\beta$, zero for $2\leq r\leq N$ and strictly positive for $r=1$. Sender level 1 has payoff $\epsilon-\alpha>0$ versus zero for honesty. Thus both distributions are best responses. For uniqueness, the game is strategically equivalent to the zero-sum game $W=L-\alpha d+\beta r$, maximized by sender and minimized by listener. Any optimal strategies may be cross-paired; against the displayed full-support optimal opponent, level zero is strictly suboptimal and all supported positive levels must be indifferent. The adjacent difference equations and normalization uniquely specify both distributions. Expectations follow by summation.\end{proof}
For any finite $N$ the inequalities are feasible, for example $\alpha=\min(\epsilon,\Delta)/(2N)$ and $\beta=\Delta/(2N)$. A sufficient lower bound for all strict best-response margins along the path is $g_*=\min(\alpha,\beta,\epsilon-\alpha,\Delta-\alpha(N-1),\Delta-N\beta,p-\alpha)>0$. Entrywise perturbations of $L$ smaller than $g_*/2$ preserve these strict comparisons. For $N=5,p=.4,\epsilon=.1,\alpha=\beta=.04$, equilibrium sender probabilities are $(7,2,2,2,2)/15$ and listener probabilities $(2,2,2,2,7)/15$; expected depths are $7/3$ and $11/3$. Best responses beyond $(N,N)$ can return to low levels: escalation is not a theorem of irreversible evolutionary progress.
\subsection{Diminishing returns and a stopping bound}
A distinct extension permits depth-dependent detectable benefits $\Delta_i=\Delta_1\theta^{i-1}$, $0<\theta<1$, $0<\Delta_1<p<1/2$. Use the same parity channel with $\epsilon_i=p-\Delta_i>0$ at level $i$, and nondecreasing cumulative sender and listener costs $A_i,B_i$ with $A_0=B_0=0$ and increments $a_i=A_i-A_{i-1}>0$, $b_i=B_i-B_{i-1}>0$. The following is a local-invasion result, deliberately distinguished from the full best-response game above.
\begin{theorem}[Local escalation and finite cutoff]\label{th:cutoff}
For the prescribed sequence of single-step invasions from $(0,0)$, sender invasion to $(1,0)$ is profitable iff $p>a_1$. Listener invasion $(i,i-1)\to(i,i)$ is profitable iff $\Delta_i>b_i$. Sender invasion $(i,i)\to(i+1,i)$ is profitable iff $\Delta_i>a_{i+1}$. These are exact conditions for each indicated substitution. If $b_i\geq b_*>0$ and $a_i\geq a_*>0$, no arbitrarily deep such staircase can be strictly selected; in particular each completed depth $i$ requires $\Delta_1\theta^{i-1}>b_*$. With constant increments $b_i=b_*$, the greatest depth satisfying this listener condition is $\max(0,\lceil \log(\Delta_1/b_*)/\log(1/\theta)\rceil)$, before accounting for sender constraints.
\end{theorem}
\begin{proof} At each listener step the error drops from $p$ to $p-\Delta_i$, while cost increases by $b_i$. At each sender step it rises from $p-\Delta_i$ to $p$, while cost increases by $a_{i+1}$. At depth one without verification the sender receives $p-a_1$. Subtraction gives the three inequalities. Geometric decay and positive lower costs give the cutoff, with strict inequality determining the ceiling convention.\end{proof}
In this variant other mutations can be profitable (e.g. reducing unused listener capacity against an undetectable sender). The theorem shows existence and stopping of a specified adaptive path, not uniqueness of the mutation order or global convergence. The hard observation hierarchy, residual trace, and the availability of heritable changes in capacity are structural assumptions. The theory selects among these capacities rather than deriving the repertoire from neural development.

\section{What does a decision to check reveal?}\label{sec:people}

In the baseline a less reliable command is also harder to check. A person who stops checking may therefore be responding to restricted access even while expecting more errors. To separate the two effects we start with two experiments in which the answer was guaranteed. We then release that guarantee in the model.

\subsection{Two published choices at the same price}\label{sec:published}

In the Rely-or-Verify game a receiver could rely on a sender's message for \$1.50 if correct and zero otherwise, or pay \$0.50 for a sure correct answer worth \$1.00 net. The two-option menu did not allow reversing the message. Table~\ref{tab:rv} converts published reliance rates into verification rates by complementation. Both studies varied information about the sender. They used different contrasts.

\begin{table}[htbp]\centering
\caption{Paid verification following different sender histories. $N$ refers to the game sample in each study. Differences use the displayed percentages.}\label{tab:rv}
\small
\begin{tabular}{@{}llrrr@{}}\toprule
Source & Sender condition & Rely & Verify & Change in verification\\\midrule
Study 4, $N=195$ & Honesty & 57\% & 43\% & \\
\cite{levine} & Prosocial lie & 37\% & 63\% & $+20$ pp\\\addlinespace
Study S8, $N=434$ & Unconditional honesty & 51.6\% & 48.4\% & \\
\cite{jensen} & Looking & 47.5\% & 52.5\% & $+4.1$ pp\\\bottomrule
\end{tabular}
\end{table}

Levine and Schweitzer \cite[Study 4 and Appendix A]{levine} report $\chi^2(1)=7.75$, $p<.01$ for reliance. Of 500 recruits, 457 passed comprehension checks and completed the study. Only 195 played this game. In the separate trust game ($N=262$), passing money went in the other direction, from 40\% to 57\%. Willingness to entrust money and willingness to accept a factual message thus need separate outcomes. Jensen et al.\ \cite[supplement, Study S8]{jensen} compared unconditional honesty with a policy of looking at consequences before deciding what to say. They report $\chi^2(1)=0.75$, $p=.388$. This contrast does not establish a difference or equivalence. We retain the original tests, without pooling, imputing individual responses or recovering counts from rounded percentages. The respective rounding uncertainties in the displayed contrasts are at most 1 and 0.1 percentage points under nearest rounding, in addition to sampling uncertainty.

\paragraph{A threshold reading of the data.}
Let $e$ be the receiver's subjective probability of an error. For a risk-neutral receiver concerned only with own earnings, with no extra effort cost and ties resolved toward reliance, verification occurs when $1>1.50(1-e)$, i.e.\ $e>1/3$. The choice therefore measures one tail of a belief distribution under these assumptions. It cannot determine its mean. Indeed if $0\le e\le B$ with $B>1/3$ and $v=\Pr(e>1/3)$ then
\begin{equation}\label{eq:belief}
 \frac{v}{3}\ \le\ \mathbb E e\ \le\ \frac{1-v}{3}+Bv .
\end{equation}
These bounds are sharp in closure. Put the lower group at zero and the upper group just above $1/3$ for the infimum, or put them at $1/3$ and $B$ for the maximum. Even imposing the model's extra restriction $B=1/2$, the two Study 4 plug-in intervals are approximately $[.143,.405]$ and $[.210,.438]$. The larger verification share is compatible with a lower mean perceived error. These are identification bounds conditional on a decision rule and displayed shares, not confidence intervals. Social preferences, changes in the sender's payoff and attitudes to risk can all affect this choice.

The normalized price $1/3$ exceeds the linked model's maximal gain $1/8$ in \eqref{eq:G}. The games guarantee access. Applying the linked model to them would assign the wrong technology. Neither experiment varies access or calibrates a map from a sender history to $m$. Neither measures selection across generations.

\subsection{Access as a separate intervention}\label{sec:access}

Keep the signal condition of Theorem~\ref{th:dep} that gives $A=\max(p,q)$. Randomly assign error probability $m/2$, successful access probability $\rho$ and a posted fee $t\ge0$, all in known units with a unit reward for correctness. Assume known accuracies, risk neutrality and a stable distribution of types $(a,c)$, where $a=2(1-q)\in[0,1]$ and $c\ge0$ is an internal cost paid on attempting a check. Allow arbitrary dependence between $a$ and $c$. The receiver decides before seeing the message, falls back on it if access fails and pays the fee regardless of success. With ties declined, the purchase probability is
\begin{equation}\label{eq:buy}
 P(m,\rho,t)=\Pr\!\left\{\rho\,\pos{m-a}/2>c+t\right\}.
\end{equation}
This probability is a one-decision response. The state variable $x$ in \eqref{eq:ode} is a trait frequency on a slower time scale.

With fixed access, checking is weakly increasing in $m$. With $\rho=1-m$ it is weakly increasing up to $1/2$, vanishes at both endpoints, and is zero for $t\ge1/8$. Individual positive regions in $m$ are intervals by \eqref{eq:roots}, allowing the zero-cost limit. There need not be just one peak after aggregation. For example, at zero fee take equally frequent types $(a,c)=(0,.12)$ and $(.6,.019)$. They check on disjoint intervals centered at $.5$ and $.8$.

\begin{proposition}[Sharp bounds from guaranteed access]\label{prop:envelope}
Write $F_0(z)=P(z,1,0)$ for $0\le z\le1$ and extend it by zero to $z<0$. For $0<\rho\le1$ and $z=m-2t/\rho$,
\begin{equation}\label{eq:envelope}
 F_0(\rho z)\ \le\ P(m,\rho,t)\ \le\ F_0(z).
\end{equation}
Each bound is attainable simultaneously at all designs for any given feasible $F_0$.
\end{proposition}
\begin{proof}
Set $V=2c$, $U=a+V$ and $\lambda=\rho^{-1}-1$. The event in \eqref{eq:buy} is exactly $U+\lambda V<z$, including zero costs. Since $0\le V\le U$, its probability lies between those for $U<\rho z$ and $U<z$. On $U<1$ keep the same $U$ and set $V=U$ for the lower bound (perfect cue), or $V=0$ for the upper bound (costless effort). Put all remaining mass at $(U,V)=(1,0)$ in both cases.
\end{proof}

For instance, on the linked path at $m=.8$, zero-fee uptake must lie between full-access uptake at $.16$ and at $.8$. A violation in populations with the same type distribution would reject at least one maintained assumption. A fee variation alone at fixed access only changes the threshold $z$.

\section{What can finitely many access levels identify?}\label{sec:identify}

Define $D_\lambda(z)=\Pr(U+\lambda V<z)$, observable for $0\le z\le1$ from the zero-fee curve. The access symbol $\rho$ is local to Sections~\ref{sec:people}--\ref{sec:trait} and unrelated to assortment in Proposition~\ref{th:assort}. This is a random-coefficient binary choice problem related to \cite{gautier,gaillac}. Each curve shows only a restricted part of a projection. The missing region matters because the largest admissible $m$ is one. The next result gives an explicit inversion on the observable triangle and quantifies the worst ambiguity at an omitted access level. The proof of the second part uses the null-space idea of finite-direction tomography \cite{louis}.

\begin{theorem}[Observable types and omitted access levels]\label{th:identify}
\leavevmode
\begin{enumerate}
\item Knowing the population curves $D_{\lambda_j}$ for any sequence of distinct positive $\lambda_j\downarrow0$ identifies the joint law restricted to $U<1$, including atoms, and the total remaining mass. The allocation of the mass at $U\ge1$ is invisible to every admissible design.
\item Fix any finite set of access parameters $\lambda_i\ge0$. At any other finite $\lambda_*\ge0$ and $0<z_*<1$, the supremum of the absolute difference in $D_{\lambda_*}(z_*)$ between two laws agreeing on all the measured curves is one. This holds even for smooth densities compactly supported in $0<V<U<1$, without a common bound on their height.
\end{enumerate}
\end{theorem}
\begin{proof}
For part 1, $D_{\lambda_j}(z)\uparrow\Pr(U<z)$ by the strict inequality. For an integer $k\ge1$, compute
\[
 H_k(z,\lambda)= k\int_0^z(z-w)^{k-1}D_\lambda(w)\,dw
 =\mathbb E\pos{z-U-\lambda V}^{k}.
\]
On $U<z$ expand the untruncated power. Terms changed by truncation have $z-\lambda\le U<z$, since $V\le1$ there. Thus
\[
 H_k(z,\lambda)=\sum_{j=0}^k \binom{k}{j}(-\lambda)^j
 \mathbb E\!\left[(z-U)^{k-j}V^j{\bf1}_{U<z}\right]+o(\lambda^k).
\]
Indeed the error is bounded by $\lambda^k\Pr(z-\lambda\le U<z)$, and an atom at $z$ is excluded. Successive subtraction and division along the sequence recover every coefficient, in particular $\mathbb E[V^k{\bf1}_{U<z}]$. Polynomials are dense in the continuous functions on $[0,1]$, so these moments and the mass determine the measure of $V$ on $U<z$. Varying $z$ through one identifies the joint restriction. The event never includes $U\ge1$.

For part 2 let $K\ge1$ be the number of measured directions, $r=U+\lambda_*V-z_*$, $v=V$ and $b_i=\lambda_i-\lambda_*\ne0$. Take a small open rectangle around $(0,v_0)$ inside the transformed triangle, possible for sufficiently small $v_0>0$. Each measured linear form is $z_*+r+b_i v$. For any smooth function supported compactly in the rectangle, applying
\[
 \mathcal L=\prod_{i=1}^{K}\left(\partial_r-b_i^{-1}\partial_v\right)
\]
gives a signed density with zero pushforward in every measured direction. In fact integration by parts kills any smooth test function of the corresponding linear form.

Choose nonnegative smooth unit-integral functions $\phi(v)$ inside the vertical interval and $\tau$ supported in $(-1/4,1/4)$. Put
\[
 g_\epsilon(r)=\epsilon^{-1}\big[\tau((r+\epsilon)/\epsilon)
                    -\tau((r-\epsilon)/\epsilon)\big],\qquad
 f_\epsilon=\chi J^K g_\epsilon,
\]
where $J$ integrates from $-\infty$ and $\chi$ is a smooth compact cutoff in the horizontal interval equal to one near zero. The first primitive has height at most one and support of length $O(\epsilon)$ because the two masses cancel. All further primitives are $O(\epsilon)$ uniformly on this bounded interval. By the product rule,
\[
 h_\epsilon=\mathcal L(f_\epsilon\phi)
       =g_\epsilon\phi+R_\epsilon,\qquad \|R_\epsilon\|_1=O(\epsilon).
\]
Indeed every term except the leading one contains at least one primitive. The positive and negative parts of $h_\epsilon$ have equal mass $1+O(\epsilon)$. Normalize each to a probability. Their measured projections agree, whereas the difference on $r<0$ tends to one because the two main bumps are on opposite sides. To obtain smooth densities, convolve both probabilities with the same smooth probability kernel supported in a ball of radius $\epsilon/4$. Projection commutes with convolution, the main bumps stay on their respective sides, the error remains small in total variation, and support stays in the triangle for small $\epsilon$. For no measured directions two separated bumps suffice.
\end{proof}

\paragraph{A hundred-type example without ties.}\label{par:hundred}
Let $h=.001$, $i=0,\ldots,99$ and set $\alpha_i=.3+ih$, $\beta_i=.7+h/2-ih$. Use equal weights and let $U=\alpha_i$. In population A set $U+2V=\beta_i$, in B set $U+2V=\beta_{(i+1)\bmod 100}$. All types have $0<V<U<1$. At access $1$ and $1/3$ the lists of thresholds agree up to permutation, hence so do all purchase curves at every price. At access $1/2$, the threshold $U+V$ is the average of each pair. A always gives $.50025$. In B, 99 pairs give $.49975$ and one gives $.54975$. At $m=.5$, $t=0$ this gives 0 versus 99 purchases per hundred. This is a constructed population comparison. The discrepancy arises because almost everyone is close to indifference.

\paragraph{One finite, stable target.}
The inversion uses arbitrarily accurate population curves and high-order limits. For a simpler estimand, assign $m$ uniformly on $[0,1]$ independently in two zero-fee arms. Write $R_\lambda=\int_0^1 D_\lambda(w)\,dw$. Then
\[
 R_0-R_\lambda=\mathbb E\min\{\lambda V,(1-U)_+\},\qquad
 0\le\mathbb E[V{\bf1}_{U<1}]-\frac{R_0-R_\lambda}{\lambda}
 \le F_0(1)-F_0(1-\lambda)\quad(\lambda>0).
\]
The first identity follows by integrating the indicator. A loss in the difference quotient occurs only for $1-\lambda\le U<1$, where $V\le1$. This gives a bound for one effort moment using mean purchase rates and two full-access endpoints.

\section{From demand to the value of a verification trait}\label{sec:trait}

A large change in checking need not imply a large change in fitness. In the hundred-type example the 99 extra buyers each gain only $1/16000$ at zero fee. We now make the evolutionary link explicit. The distinction between an obligatory and an optional check is essential.

Consider a rare trait that makes verification \emph{available} at maintenance cost $\kappa>0$ per encounter. A carrier observes the encounter's $(a,c)$ before deciding whether to pay $c$. Assume encounters are drawn from the same distribution for all carriers, their payoffs enter fitness linearly, and a noncarrier follows the message. There is no experimental fee in this environment. At fixed $m,\rho$ the option is worth
\begin{equation}\label{eq:option}
 W(m,\rho)=\mathbb E\!\left[\max\{0,\rho\,\pos{m-a}/2-c\}\right],
 \qquad \dot y=y(1-y)(W(m,\rho)-\kappa),
\end{equation}
where $y$ is carrier frequency. This extension has a different timing from \eqref{eq:ode}, where the verifier always pays. It does not import the phase portrait of that system. If types are fixed across lineages, each lineage instead has its own invasion criterion.

\begin{theorem}[A randomized price and a sharp grid bound]\label{th:grid}
Let $W_L(m)=W(m,1-m)$, $T=1/8$. With a fee drawn independently and uniformly on $[0,T]$, the population purchase rate on the linked path is $W_L(m)/T$. Thus an optional trait can invade at fixed $m$ exactly when this rate exceeds $8\kappa$.

For a grid $1/2=m_0<\cdots<m_J=1$ of largest spacing $h$, let $M_g=\max_j W_L(m_j)$. Then
\begin{equation}\label{eq:grid}
 M_g\ \le\ \max_{0\le m\le1} W_L(m)\ \le\ M_g+h^2/8 .
\end{equation}
The constant is sharp, even among single types. In contrast, with unrestricted type mixtures the set $\{m:W_L(m)>\kappa\}$ can have any prescribed finite positive number of components for suitable $\kappa>0$.
\end{theorem}
\begin{proof}
For any nonnegative surplus $w\le T$ the probability of a lower uniform fee is $w/T$. Here the maximum gross gain is at most $T$. Conditioning on the type proves the rate formula. More generally the option value is the area under the purchase curve in the fee, by integration of its indicator.

For one type on this path the option value is
\[
 w(m)=\max\{0,(1-m)(m-a)/2-c\}
     =\max\{0,H-c-(m-b)^2/2\}.
\]
It is nondecreasing up to $1/2$, and $w(m)+m^2/2$ is the maximum of a convex quadratic and an affine function. Both properties survive averaging. On any grid interval $[d,e]$, convex interpolation therefore gives
\[
 W_L(m)\le \frac{e-m}{e-d}W_L(d)+\frac{m-d}{e-d}W_L(e)
                       +\frac{(m-d)(e-m)}{2}.
\]
The final term is at most $h^2/8$. For equality take $b$ at the midpoint of a longest interval, $a=2b-1$ and $c=H-h^2/8\ge0$, since $H=(1-b)^2/2$. Every grid value is zero and the peak is $h^2/8$.

Finally choose $r$ distinct peak locations $b_j$ in $(1/2,1)$ and a common radius $d>0$ small enough that their closed radius-$d$ intervals are disjoint and contained in $(1/2,1)$. Choose $a_j=2b_j-1$, $c_j=(1-b_j)^2/2-d^2/2>0$. With equal masses each peak of $W_L$ is $d^2/(2r)$, zero between intervals. Any $\kappa$ strictly between zero and this height leaves exactly $r$ components.
\end{proof}

The sharp bound is additive in payoff units. Four nontrivial measurements at $.5,.625,.75,.875$ plus the known zero at $1$ limit the possible missed peak to $1/512$ of the reward. A grid can thus tightly bound the best payoff while leaving an unmeasured purchase rate almost unrestricted. If the measured maximum exceeds $\kappa$, some environment favors invasion. If the upper bound is at most $\kappa$, none does. Intermediate values leave the sign unresolved. These statements concern environments held fixed during invasion.

\subsection{A five-arm test with a social message}\label{sec:test}

This is a proposed design. Randomize consenting adults after comprehension checks, one paid decision per person. Use a recorded binary recommendation from an informed sender following a disclosed randomized reporting rule. Construct a balanced bank by state and error status, sampling independently with replacement with assigned error rate $m/2$. Keep sender compensation independent of the receiver's choice. Announce both accuracy and access. An attempt costs the posted fee even if it fails. On success a second signal of disclosed accuracy $q$ is available, generated independently of the recommendation conditional on the state. On failure the message is used. Draw $q$ from the same law in every arm, for example $1$ and $.8$ with equal probability. Elicit the attempt before revealing either signal. Apply the more accurate available source automatically so that a separate integration error cannot obscure the attempt decision. Pay a base amount covering the largest fee plus a unit correctness bonus less any fee.

\begin{center}\small
\begin{tabular}{@{}lrrrrl@{}}\toprule
Arm & $m$ & Message correct & Access $\rho$ & Fee ceiling & Purpose\\\midrule
A & .500 & .7500 & .500 & .125 & Midpoint\\
B & .625 & .6875 & .375 & .125 & Linked grid\\
C & .750 & .6250 & .250 & .125 & Linked grid\\
D & .875 & .5625 & .125 & .125 & Restricted access\\
E & .875 & .5625 & .500 & .125 & Restored access\\\bottomrule
\end{tabular}
\end{center}

Draw the fee uniformly and independently up to the ceiling. Write $p_i$ for the unconditional purchase rate in arm $i$. Two restrictions are $p_E\ge p_A$ (same access, more errors) and $p_E\ge p_D$ (same error, easier access). In addition $p_D\le7/16$ by its maximum gross gain. The stronger pattern $p_D<p_A\le p_E$ would demonstrate a decline under linked changes that disappears at fixed access. Strict decline is an empirical question for mixtures. For A--D we have $W_L=p_i/8$. In E the fee range can truncate surplus, so the rate need not give the full option value.

\begin{proposition}[A sharp prediction for restored access]\label{prop:restore}
With $q=1$ or $.8$ equally likely, let $d=p_D$ and $e_R=p_E$. Even allowing the effort cost distribution to depend on $q$,
\begin{equation}\label{eq:restore}
 0\le d\le 27/80,\qquad
 e_R\ \ge\ B(d):=\max\left\{\frac{16}{7}d,\ 4d-\frac38\right\}.
\end{equation}
For each feasible $d$ the lower bound is attainable. For example, a population purchase rate of 30\% under restricted access requires at least 82.5\% with restored access.
\end{proposition}
\begin{proof}
In units of the fee ceiling the gross gains in D are $g=7/16$ for a perfect cue and $g=19/80$ for the other cue. In E they are $4g$. For effort $s=c/T$ the purchase probabilities conditional on type are $d_s=(g-s)_+$ and $e_s=\min\{1,(4g-s)_+\}$. Hence $e_s\ge\min(1,4d_s)$. This gives $e_s\ge(16/7)d_s$ for the perfect cue and $e_s\ge4d_s$ for the other. Write $d=d_1+d_2$ for the two contributions weighted by their frequencies. Then $d_1\le7/32$, $d_2\le19/160$, and $e_R\ge4d-(12/7)d_1$. Taking $d_1=\min(d,7/32)$ yields \eqref{eq:restore}. To attain it, assign zero effort to the required fraction of the perfect-cue group first, then to the required fraction of the other group. Give everyone else costs high enough to decline even in E. Both linear bounds are attained on their respective ranges.
\end{proof}

The sharp prediction concerns rates averaged over randomized prices. It does not apply to Table~\ref{tab:rv}. With zero effort in both cue groups, the predicted A--E rates are $(.6000,.6375,.5500,.3375,.9750)$. These are model benchmarks and componentwise upper bounds, not observations. If effort is required to be independent of cue quality the inequality still holds, but its lower envelope need no longer be attainable.

\paragraph{Proposed analysis.}
Designate $p_E-p_D$ as the primary access contrast and $p_E-p_A$ as the fixed-access diagnostic. Report all arm proportions and the linked contrast $p_D-p_A$. For independent observations with $n$ per arm, simultaneous bands of half-width $\delta=\sqrt{\log(10/\alpha)/(2n)}$ around the five empirical rates, clipped to $[0,1]$, have coverage at least $1-\alpha$ by Hoeffding's inequality and a union bound. Subtract interval endpoints to bound contrasts. In the equal mixture, $H_E<B(L_D)$ or $L_D>27/80$ rejects the joint assumptions at familywise level at most $\alpha$. For interval endpoints $L_i,H_i$ the same event gives
\[
 \frac{\max_{i=A,\ldots,D}L_i}{8}\ \le\ \max_m W_L(m)\
 \le\ \min\left\{\frac18,\frac{\max_{i=A,\ldots,D}H_i}{8}+\frac1{512}\right\}.
\]
At $\alpha=.05$, $n=1060$ per arm suffices for $\delta\le.05$. This conservative precision calculation is not a power claim or a recruitment report. With missing responses, include all assigned participants and bound each rate by coding all missing choices first as zero and then as one. Report the resulting wider bands. If prices use a finite uniform midpoint grid of $J_p$ equally spaced cells, enlarge rate bands for continuous-price targets by $1/(2J_p)$ using the threshold rule.

\paragraph{Scope of the social inference.}
A prespecified follow-up can replace the sender with a disclosed mechanical generator having identical conditional probabilities and payoffs. Under an unchanged type distribution, \eqref{eq:buy} predicts equal rates by source. A source effect would motivate measuring beliefs, social preferences or distrust of the access mechanism. Even exact agreement with every inequality would leave the sender's adaptive response, inheritance of the trait and the historical account open. A trial requires prior ethics review as applicable, informed consent and a registered analysis plan. No trial is reported here.

\section{Implications for countersuggestion and depth}
The common mechanism is an advantage from processing information beyond a command. The first model identifies when that advantage is positive and how feedback can remove it. The second removes the necessity of a private information source, establishes a coordination barrier and gives a route past it when the same trait earns a benefit against exploitation. The third gives a family of information structures for which a strictly more complex operation is required and becomes selectively advantageous in an adversarial environment. Theorem~\ref{th:bridge} links the social-cooperation and antagonistic mechanisms at the trait-payoff level; the three models are not claimed to be one universal autonomous dynamical system.

The theoretical relationship to Porshnev is therefore operational: suggestion is obedience to a command, countersuggestion is a costly alternative decision rule, and counter-countersuggestion is a sender's adaptive response that makes that rule insufficient. In the parity game the requirement of additional social observations is exact. The models distinguish such information processing from general intelligence, self-awareness, language origin, and the historical origin of Homo sapiens.

Human behavioral studies motivate, but do not establish, the evolutionary interpretation. Oey and colleagues observed audience-sensitive design of lies \cite{oey}. Tay and colleagues studied 74 children aged four to seven and found that predictions of another listener's belief were sensitive to that listener's perceptual access \cite{tay}. A contrasting resource-sharing experiment with 280 children by Baimel and colleagues found stronger evidence for cultural learning than for the tested strategic mentalizing account \cite{baimel}. The latter comparison makes it especially important to test learning and transfer directly rather than to infer an ancestral mechanism from contemporary behavior alone.

\paragraph{A separate proposed test of depth.} Randomize consenting adult participants across (i) truthful advice, (ii) nonstrategic error with matched marginal accuracy and trace statistics, (iii) strategic but nonadaptive advice, and (iv) an adaptive opponent whose choice of trace depth responds to the participant's previous verification behavior. Orthogonally vary query price and the conditional dependence structure. Use disclosed experimental incentives and a debriefing; no uncontrolled deception outside the task. In each trial participants can pay to inspect social cues before acting. Hold payoff magnitudes and expected marginal error comparable between the matched groups, and counterbalance trial order. Primary outcomes are maximum reliably acquired depth, purchased query count, accuracy net of cost, and the change in depth across blocks; a held-out nonsocial parity-like task tests transfer. Estimate treatment contrasts and uncertainty with a preregistered hierarchical analysis, separating exploration from confirmatory outcomes and specifying sample size from pilot variability. The predicted effect of adversarial adaptation is an increase in depth when the incremental information gain exceeds cost, not a universal advantage of conflict. A static noisy condition with identical conditional distributions and incentives is not distinguishable by the decision-theoretic component alone. A failure of transfer, or no depth difference from matched nonadaptive controls, would constrain the proposed mechanism.

\section{Reproducibility and scope}\label{sec:record}
The research archive contains three Python verification scripts and an analysis template for the proposed experiment. The two retained checks enumerate 2,926 signal couplings, 9,330 parity cases and 1,620 game parameter cases, as well as 6,561 coordination identities, 9,801 symmetric boundary identities, 441 assortment cases, 1,080 local invasion cases and 20 cutoff cases. The new check reconstructs the table contrasts and belief intervals from published summaries, compares threshold lists exactly, verifies the fee and projection identities on rational examples and tests the grid and restored-access bounds. The empirical input consists of published aggregate statistics only. All other numerical populations are constructed.

The phase analysis is retained from version 3.0. For $q=.9,c=.06,\eta=1$, that version reported the numerical bracket $k_*\in(.82990234375,.82990478515625)$. It has not been recomputed here. The finite checks do not certify the continuous phase portrait, the identification theorem or the behavioral assumptions. A full priority review and an independent audit of the proofs remain open.

\section{Conclusion}
The return to checking depends jointly on error and on access to corrective information. At fixed access, greater error makes checking weakly more valuable. Coupling the two variables can reverse that effect. In a heterogeneous population the number of selection intervals is no longer fixed. A practical implication is that an experiment need not recover every participant's latent costs to estimate the benefit of having a choice. Random prices measure that benefit directly under the specified decision rule. A separate intervention restoring access tests one reason for a fall in verification. Neither result identifies the historical origin of human cognition.

\subsection*{Contribution and disclosure}
Viktor Diakin initiated and directed the project and is responsible for its interpretation and verification. The earlier revision documented the first two configurations jointly for mathematical derivations, computational checks and drafting. The following list identifies each configuration separately.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item OpenAI ChatGPT, GPT-6.2 (High). Version 3.0 work as recorded above.
\item OpenAI ChatGPT, GPT-6.2 Sol (Extra High). Version 3.0 work as recorded above.
\item OpenAI ChatGPT, GPT-6.3 Astra (Extra High). Version 4.0 derivations, literature review, aggregate calculations, test design, code and manuscript revision.
\end{itemize}
No participants were recruited, no individual records were used, and the proposed experiment has not been conducted or preregistered.

\end{document}